\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=1in,vmargin=0.94in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={How imaginary-time resolution changes the memory of Ising bonds},pdfauthor={Yan Ru Pei},pdfkeywords={transverse-field Ising model, data augmentation, spin glass, imaginary time, disorder dynamics}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Sc}{\mathcal S}
\newcommand{\cB}{\mathcal B}
\newcommand{\LL}{\mathcal L}
\newcommand{\eps}{\varepsilon}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries How imaginary-time resolution changes\\ the memory of Ising bonds}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\quad\textperiodcentered\quad\small\href{https://doi.org/10.5281/zenodo.25501230}{https://doi.org/10.5281/zenodo.25501230}}
\begin{document}
\maketitle

\begin{abstract}
How many snapshots of an imaginary-time spin path reproduce the memory decay of a bond update that sees the whole path? We freeze the magnitudes of Gaussian bonds and update their signs. Each rate-one clock observes a fresh transverse-field spin path at $m$ times and redraws a block of signs from its posterior. Let $F(t)$ be the stationary autocorrelation of the thermal spin correlation at fixed distance, averaged over magnitudes. For equally spaced snapshots and $k=\lceil m/2\rceil$ we prove
\[
 -\log F(t)\asymp \log^2(1+t)+(t h^{2k})^{1/(k+1)}
\]
uniformly in $m$ and bounded transverse fields $h\ge0$ at fixed positive temperature. At fixed $h>0$, the threshold for attaining the complete path's $\log^2 t$ order is $\log t/\log\log t$ snapshots to leading order. No deterministic schedule improves this threshold. The bounds hold on finite graphs of bounded degree with bounded clock multiplicity per edge, for isolated bounded blocks or whole-graph observations with updates covering vertex stars.
\end{abstract}

\section{The experiment}

How well does a spin configuration record the signs of the interactions that produced it? A way to ask this dynamically is to observe the spins, draw the unknown signs again given what was seen, and repeat. A sign that can be inferred accurately changes rarely. In a transverse field we can vary how much of the imaginary-time spin path the observer sees. At a fixed positive field, one and two observations give the same power of time in the decay of memory. The third changes the power, the fourth leaves it unchanged, and this pattern continues for fixed sampling times. When the sample size grows, placement also matters. Even an arbitrarily large number of observations in a sufficiently short interval can give just the one-snapshot decay order.

Let $\mathcal G=(V,E)$ be a finite connected simple graph. Write its independent standard Gaussian couplings as $J_e=a_e\eps_e$, where the magnitudes $a_e$ are independent half-normal variables and the signs are independent fair bits in $\{-1,1\}$, independent of the magnitudes. Fix $0<\beta<\infty$. On a subgraph $W$ use the Gibbs state
\[
 \rho_W=\frac{e^{\beta A_W}}{Z_W},\qquad
 A_W=\sum_{ij\in E(W)}J_{ij}Z_iZ_j+h\sum_{v\in V(W)}X_v,
 \qquad Z_W=\Tr e^{\beta A_W}.
\]
Here $X,Z$ are the Pauli matrices, the physical Hamiltonian is $-A_W$, and $h\ge0$. There is no longitudinal field.

An observation comes from one sample of the periodic spin path on $[0,\beta)$ for this state. The path has a factor $h$ per flip and diagonal weight
\begin{equation}\label{pathlaw}
 \exp\left(\sum_{ij\in E(W)}J_{ij}\int_0^\beta s_i(u)s_j(u)\,du\right).
\end{equation}
Sum over initial spins and flip labels and integrate over ordered flip times, with the final spins equal to the initial ones. The ordered expansion of the matrix exponential gives total mass $Z_W$. The distribution at time zero is $\langle s|\rho_W|s\rangle$ in the $Z$ basis. See also \cite[\S2.3]{BG}. We write $\Sc$ for either a deterministic set of $m$ distinct times including zero or the entire circle. The observer sees all spins of $W$ at times in $\Sc$. These slices are generally dependent. Use the same schedule at each update in a run. It may vary between runs, even with the time horizon.

\paragraph{The update.}
Fix a covering family $\cB$ of nonempty edge sets in advance. Each $B\in\cB$ has an independent rate-one clock. When it rings, sample a fresh path on the specified graph $W$ and record the observation $Y$. Then redraw the signs in $B$ jointly, conditional on $Y$, the magnitudes and the signs outside $B$. Use the fair product prior and the normalized path law, including $Z_W^{-1}$ in the likelihood. Signs outside $B$ stay unchanged. We consider two experiments.
\begin{enumerate}
\item[\textup{(I)}] \textbf{Isolated blocks.} Each $B$ has at most $\ell$ edges. The observation graph consists of these edges and their endpoints.
\item[\textup{(II)}] \textbf{Whole graph.} The observation graph is $\mathcal G$. For each vertex, some $B$ contains all its incident edges. For example one may give the star at each vertex its own clock.
\end{enumerate}
The magnitudes stay fixed. Conditioning on the observation shows that the fair product law of signs is stationary. Clock time $t$ counts updates in rate-one units. Imaginary time $u$ in \eqref{pathlaw} belongs to one draw from the Gibbs state.

\paragraph{The quantity retained.}
For distinct $x,y$ at distance $r$, set
\[
 f(\eps)=\Tr(Z_xZ_y\rho_{\mathcal G}),\qquad
 F(t)=\E_a\E\big[f(\eps(0))f(\eps(t))\mid a\big].
\]
We suppress $a$ in $f$. The inner expectation starts at uniform signs. A flip at $x$ gives $f$ zero sign mean. We use the equal-time response on the full graph for every observation rule. There is no normalization by the initial mean square.

\begin{theorem}\label{main}
Suppose the degree is at most $D$, each edge belongs to at most $b$ blocks, and $0\le h\le H<\infty$. Put $L=\log(1+t)$ and
\[
 \Psi=\Psi(t,h)=L^2+
 \begin{cases}
 (t h^{2k})^{1/(k+1)},\quad k=\lceil m/2\rceil,&|\Sc|=m<\infty,\\
 0,&\Sc\text{ the entire circle}.
 \end{cases}
\]
Fix $0<\gamma\le\beta$. Call a finite schedule separated if the successive circular gaps are at least $\gamma/m$. For one mark the gap is $\beta$. There are constants $c,C,c_0,t_0>0$ depending only on $\beta,H,D,b$ and, in \textup{(I)}, $\ell$, with $C,c_0,t_0$ also allowed to depend on $\gamma$. For $t\ge t_0$ the following upper bound holds for every schedule. The lower bound holds for separated schedules and for complete observation.
\begin{align}
 0\le F(t)&\le
 \begin{cases}
   \exp(-cr\Psi)&\text{in \textup{(I)}},\\
   \exp(-c\Psi)&\text{in \textup{(II)}},
 \end{cases} \label{upper}\\
 F(t)&\ge\exp(-Cr\Psi)
 \quad\text{in both experiments if}\quad
 1\le r\le \frac{c_0}{t^{-1}+h^2/\Psi}.\label{lower}
\end{align}
\end{theorem}

At fixed $r$, we thus have $-\log F(t)\asymp\Psi$ for separated schedules and for complete observation, uniformly in volume, number of marks and $h\in[0,H]$. Any fixed schedule of distinct times is separated for some $\gamma>0$. For fixed times and $h>0$ the first few orders of $-\log F(t)$ are
\[
\begin{array}{c|ccccc}
\text{observed slices}&1,2&3,4&5,6&7,8&\text{complete path}\\ \hline
\text{order as }t\to\infty&t^{1/2}&t^{1/3}&t^{1/4}&t^{1/5}&\log^2 t .
\end{array}
\]
At $h=0$ a path is constant, and all rules give the logarithmic square. For $m=1$ the two terms balance at $h\asymp\log^2(1+t)/\sqrt t$.

\begin{corollary}\label{threshold}
Fix $r$ and $h>0$. A sequence of separated schedules attains the complete path order $-\log F(t)\asymp L^2$ if and only if
\[
 \frac{\log t}{\lceil m/2\rceil+1}-2\log L
 \quad\text{is bounded above as }t\to\infty .
\]
The condition is necessary for every deterministic schedule. In particular, for fixed $0<\delta<1$, equally spaced observations with $m\ge(1+\delta)L/\log L$ suffice. With $m\le(1-\delta)L/\log L$ the ratio $-\log F(t)/L^2$ diverges regardless of placement.
\end{corollary}

\begin{proof}
The second term in $\Psi$ divided by $L^2$ equals the exponential of the displayed expression times $h^{2k/(k+1)}$. This last factor is bounded away from zero and infinity for fixed $h>0$. Apply \eqref{upper} and \eqref{lower}. At the two stated cutoffs the expression has respective leading terms $(2/(1\pm\delta)-2)\log L$ and decreases with $m$.
\end{proof}

\paragraph{Where the exponent comes from.}
A bond of size $M$ can be misread at a specified instant because the spins fluctuate on an interval of length of order $M^{-1}$. Two changes, one on either side of the instant, cost order $(h/M)^2$. A sign decision from $m$ instants remains ambiguous when about half of them are wrong. We bound the overlap between two possible observation laws from below and match it by the risk of majority prediction on an unusually strong path. For separated times, the relevant number of errors is $k=\lceil m/2\rceil$, including ties. A path of $r$ such bonds costs order $rM^2$ in negative log probability. Balancing $M^2$ against $t(h/M)^{2k}$ gives the power in $\Psi$. Thermal errors require $M$ of at least logarithmic order. With the complete path the observer can use occupation times and the error is exponentially small in $M$ even at positive field.

\paragraph{Two spatial effects.}
A local update can pass the correlation from one path to another, as the square in Section~\ref{routes} shows. A second effect concerns the initial rate of loss. Add a labelled edge $xy$ to the graph and let $k_e$ count articulation vertices separating the interiors of this new edge and $e$. Theorem~\ref{branches} shows that replacing the entire coupling on $e$ by an independent Gaussian costs order $h^{4k_e}$ in mean squared response. The same powers govern the contribution of each block clock for a single observed slice, after omitting bridges whose removal leaves $x$ connected to $y$. The constants in this second result may depend on the graph.

\subsection*{Related work}

The observation and redraw form a two-component Gibbs sampler, also called data augmentation. We use its conditional-expectation description \cite[\S3]{LWK}.

In the one-slice, isolated, classical experiment with unit magnitudes there is an exact link to Nishimori's correlated disorder \cite[eqs.~(2)--(4)]{Nish}. If $s$ is observed and $\eps'$ is the redraw, then $\tau_{ij}=\eps'_{ij}s_i s_j$ on $B$ has law
\[
  2^{|V(W)|-|B|}\frac{\exp(\beta\sum_{e\in B}\tau_e)}{Z_W(\tau)} .
\]
Indeed the spin marginal is uniform by a simultaneous gauge change of signs and spins, and the partition function is unchanged. The sampling construction of Oshima, Arai and Hukushima \cite[\S II.B]{OAH} uses a gauge transform of auxiliary bonds. Here the new gauged sample must be independent of the incoming signs given $s$. Reusing the incoming frustration pattern would change the kernel. The transverse-field gauge transformation and comparisons with a classical reference were developed by Morita, Ozeki and Nishimori \cite[\S\S2.1,4]{MON}.

Rare regions have long been used to study relaxation in disordered magnets \cite{RSP,DRS,ACCMM}. In particular, Bray \cite{Bray} gives logarithmic and square-root exponential scales for spin relaxation in diluted Ising and Heisenberg systems, respectively, with a logarithmic square in the two-dimensional Ising case. In our experiment the bond signs evolve. The temperature, graph and equilibrium spin model can stay fixed as the decay exponent changes with the observation. The rare event used below is a path of unusually large Gaussian magnitudes.

For complementary product binary channels, the equal-prior decision uses majority, with ties counted at half weight \cite[eq.~(47) in the preprint]{PW}. The small-error exponent for $m$ uses is already $\lceil m/2\rceil$. For our correlated data we obtain one inequality by revealing the trajectory outside short intervals and the other by counting cuts inside disjoint intervals. Merging overlapping intervals gives a bound for arbitrary placements, even when the number of slices grows. The single-spin path conditional on its neighbors also appears in quantum Monte Carlo \cite[\S II.B]{KRSZ}. At the final optimization step the power $1/(k+1)$ is consistent with the usual exponential Tauberian scaling \cite{Voss}. We work directly with spectral projections so that the bounds remain uniform as the transverse field vanishes.

\section{Loss of information in one update}\label{loss}

Fix the magnitudes. All inner products on sign functions use the uniform probability measure. Write $R_B$ for the transition operator of one update and $\mathcal D_B$ for its quadratic form. At stationarity, given the data and the signs outside the block, the incoming and outgoing block signs are independent with the same conditional law. Thus $R_B$ is self-adjoint and
\begin{equation}\label{risk}
 \mathcal D_B(g)=\ip{g}{(I-R_B)g}
 =\E\Var(g\mid Y,\eps_{B^c})
 =\inf_{\widehat g}\E\big[g-\widehat g(Y,\eps_{B^c})\big]^2 .
\end{equation}
The infimum runs over all predictors. The independent clocks give
\[
 \LL=\sum_{B\in\cB}(I-R_B),\qquad
 F(t)=\E_a\ip{f}{e^{-t\LL}f}.
\]
In particular the inner product is nonnegative at every magnitude vector.

For vertex signs $u$, let $\eps^u_{ij}=\eps_{ij}u_i u_j$. Multiplying each trajectory by the corresponding $u_i$ preserves the joint law under this change. Hence $R_B$ commutes with every such transformation. The sign characters
\[
 W_S(\eps)=\prod_{e\in S}\eps_e,\qquad S\subseteq E,
\]
are an orthonormal basis. The space on which the transformation acts by $u_xu_y$ is spanned by those $W_S$ whose set $\partial S$ of odd-degree vertices is $\{x,y\}$. It contains $f$. Each such $S$ contains a simple $x$--$y$ path, since every component has an even number of odd vertices. This parity argument is familiar from disorder chaos \cite{Ch,CKS,Parity}. Here $\LL$ need not be diagonal in this basis.

\subsection{Two possible sign configurations}

Write
\[
 d(M)=e^{-2\beta DM}+
 \begin{cases}
 (c_* h/M)^{2k},&|\Sc|=m\le M,\\
 0,&\text{otherwise},
 \end{cases}
\]
where $c_*>0$ will be small enough that $c_* H\le 1$. Constants below may change between displays, always with the dependencies of Theorem~\ref{main}. In particular we must keep track of factors exponential in $m$.

\begin{lemma}\label{overlap}
Consider two sign configurations on the observation graph related by flipping all the signs incident to a vertex $v$. If those magnitudes are at most $M\ge1$, the laws $P,Q$ of the observation satisfy
\[
 \int\min(dP,dQ)\ge c\,d(M).
\]
\end{lemma}

\begin{proof}
The partition functions agree. The ratio of the two weights in \eqref{pathlaw} lies between $\exp(-2\beta DM)$ and $\exp(2\beta DM)$. This proves the exponential bound even for complete observation. Discarding data can only increase the overlap.

Suppose $m\le M$ and $h>0$. By the vertex flip, $Q$ is obtained by negating just the measured values of the spin at $v$ in a sample from $P$. Put an interval of radius $\tau=\beta/(8M)$ around each mark and merge intersecting intervals. Their union covers at most a quarter of the circle. Each resulting arc with $j$ marks has length $s\le2j\tau$ and a margin of length $\tau$ beyond each extreme mark.

Draw a path under $P$. In both experiments reveal the other spin paths and the path of $v$ outside the arcs. In the second experiment negate only the reported values at $v$. Forgetting the extra information gives the required marginals. Given that information the interiors are independent single-spin bridges. On an arc the longitudinal field has absolute value at most $DM$, so dropping it changes any conditional probability by a factor at most $e^{2DMs}\le e^{Cj}$.

At zero longitudinal field restrict to no flips from the first to the last mark on this arc. For endpoints $i,i'$ the restriction has probability
\[
 \frac{(e^{2\tau hX})_{i,i'}}{(e^{s hX})_{i,i'}}
 =\begin{cases}
 \cosh(2\tau h)/\cosh(sh)& i=i',\\
 \sinh(2\tau h)/\sinh(sh)& i\ne i'.
 \end{cases}
\]
Both ratios are at least $c/j$ since $2\tau\le s\le 2j\tau$ and $sh\le\beta H$. Indeed the restricted propagator between extreme marks is the identity. Given this restriction, the common reported value is the midpoint of a bridge of length $2\tau$. Opposite endpoints give a fair bit. For equal endpoints the smaller probability is $\sinh^2(\tau h)/\cosh(2\tau h)$.

After restoring the field, the two constant reports on this arc therefore have probabilities at least $e^{-Cj}$ for one preferred choice and $e^{-Cj}(h/M)^2$ for the other. Choose the latter on half of the arcs rounded down, and the preferred value on the rest. Both the resulting report and its negative use at most $k$ nonpreferred values. By conditional independence, each has probability at least
\[
 e^{-Cm}\min(1,h/M)^{2k}\ge(c_* h/M)^{2k},
\]
since $m\le2k$ and $h\le H$. Integrate over the common side information. The maximum of the exponential and finite-slice bounds controls their sum up to a factor of two.
\end{proof}

\begin{lemma}\label{orbit}
Suppose a block contains all the observed edges incident to $v$ and these have magnitude at most $M$. If flipping those signs negates $g$, then
\[
 \mathcal D_B(g)\ge c\,d(M)\|g\|_2^2 .
\]
\end{lemma}

\begin{proof}
Give the predictor in \eqref{risk} the two-element orbit of the signs under this flip. An empty star makes $g$ zero. Otherwise the orbit determines the exterior signs, and its two members have equal prior probabilities. The two possible values of $g$ are $z,-z$. The mean conditional variance on this orbit is
\[
 z^2\int\frac{2pq}{p+q}\,d\nu
 \ \ge\ z^2\int\min(p,q)\,d\nu ,
\]
where $p,q$ are the two densities against a common measure $\nu$, with zero integrand if $p+q=0$. This is the binary conditional-variance identity, also expressible through $\chi^2$ information \cite[Appendix A]{PW2}. Apply Lemma~\ref{overlap} and average. Additional information could only have lowered the risk.
\end{proof}

\subsection{Why frustrated blocks also lose information}

\begin{lemma}\label{block}
In \textup{(I)}, if $a_e\le M$ on $B$, then
\[
 I-R_B\ \ge\ c\,d(M)(I-P_{B^c})
\]
as quadratic forms, where $P_K$ averages all signs outside $K$.
\end{lemma}

\begin{proof}
Work first on the block sign space. Decompose it into simultaneous eigenspaces of the vertex flips on $W$. They are preserved by $R_B$. Whenever a flip acts by $-1$, Lemma~\ref{orbit} applies. It remains to bound the loss on mean-zero invariant functions $g$. This case occurs on cycles, where a product of edge signs can survive every vertex flip.

For any predictor restrict its squared error to trajectories with no spin flips. Their law at fixed signs is the classical spin law on constant paths multiplied by $Z_W(0)/Z_W(h)$, writing the field argument explicitly. By the norm bound on the transverse perturbation this ratio is at least $e^{-\beta H|V(W)|}$. In the classical experiment the conditional mean of $g$ given the spin vector is constant by gauge invariance and transitivity on spin vectors. It is therefore zero. The restricted error is at least $e^{-\beta H|V(W)|}\|g\|_2^2$. Since $|V(W)|\le2\ell$, this gives the desired estimate. Tensor with the identity on the exterior signs.
\end{proof}

\section{Decay bounds}

\subsection{Upper bound}\label{sub:upper}

In (II), take a block containing the star at $x$. Except with probability at most $2D e^{-M^2/2}$, its incident magnitudes at $x$ are at most $M$. Lemma~\ref{orbit} bounds $\LL$ below by $c\,d(M) I$ on the full $\{x,y\}$ space.

For (I), assign one covering block to each edge. A block is good when all its magnitudes are at most $M$. For sufficiently large $M$, except with probability at most $\exp(-c rM^2)$, every simple $x$--$y$ path has at least half its edges assigned good blocks. Indeed, from a path of length $n$ with at least half its assignments bad, one may greedily select at least $n/(2\ell^2 b)$ edge-disjoint bad blocks. Each selection excludes at most $\ell b$ intersecting blocks with at most $\ell$ assignments each. There are at most $2^n$ choices of witness positions, and each selected block costs at most $2\ell e^{-M^2/2}$ in probability, independently. Sum over at most $D^n$ paths for each $n\ge r$.

On the good event every $S$ with $\partial S=\{x,y\}$ meets at least $r/(2\ell)$ distinct good blocks. The comparisons on the right of Lemma~\ref{block} are diagonal in the character basis, since $P_{B^c}W_S$ vanishes exactly when $S$ meets $B$. Summing them gives $\LL\ge c r d(M) I$ on the required space.

Set $M=\alpha\sqrt\Psi$ with $\alpha>0$ small. For $\Psi\le2L^2$ we have $t e^{-2\beta DM}\ge t/\sqrt{1+t}$, so $t d(M)\ge c\Psi$ at large $t$. Otherwise $m$ is finite and $(th^{2k})^{1/(k+1)}> L^2$. This forces $m\le \alpha L\le M$ for all sufficiently large $t$. Indeed $m>\alpha L$ would bound that term by $\max(1,H^2)e^{2/\alpha}$. Thus
\[
 t d(M)\ge (c_*/\alpha)^{2k}\frac{th^{2k}}{\Psi^k}
 \ge (c_*/\alpha)^{2k}2^{-(k+1)}\Psi\ge c\Psi
\]
for $\alpha$ small enough. Since $\|f\|_2\le1$, applying the spectral bound and paying for the exceptional event proves \eqref{upper}.

\subsection{Predicting a strong bond}

We record the graphical construction used both here and in the spatial arguments below. Give every vertex a circle of length $\beta$ with Poisson cuts of rate $h$, and each edge $e$ Poisson bridges of rate $2a_e$ joining corresponding times, all independently. A spin is constant on each uncut interval and the spins across a bridge have product $\eps_e$. A diagram is consistent if these constraints admit an assignment. Weight it by $2^j$ if consistent and zero otherwise, where $j$ is the number of connected components. Given the diagram choose spins uniformly among compatible assignments.

This is the periodic random-cluster construction \cite[eq.~(2.1.17)]{Bj} with signed constraints as in \cite{Newman}. Indeed, after addition of a scalar matrix the terms in the exponent generator are
\[
 h(I+X_v),\qquad 2a_e\frac{I+\eps_eZ_iZ_j}{2}.
\]
In the ordered expansion the first matrix, divided by its rate, has all entries one on the corresponding spin. The second, divided by its rate, imposes the bridge constraint. Summing the choices of unchanged spins at cuts and then the bridges recovers \eqref{pathlaw} up to normalization. The construction also permits site-dependent cut rates.

With positive signs the weighted law is positively associated for addition of bridges and removal of cuts. For a proof, bin time finely and use independent occupancies for each Poisson process, with a vertical edge present when a cut is absent. Order distinct event types deterministically within each bin. The component count is supermodular in the open edges by submodularity of graphic rank, so the finite FKG inequality applies. In a coupling by Poisson bins the order of events and finitely many fixed marks stabilizes almost surely. The weight is bounded by $2^{|V(W)|+\#\{\text{cuts}\}}$, which is integrable. This gives the required comparisons in continuous time.

\begin{lemma}\label{strong}
Consider an edge of magnitude $a\ge1$ in a ferromagnetic chain with arbitrary other nonnegative couplings. At a given time the probability of opposite spins at its endpoints is at most $C(e^{-ca}+h^2/a^2)$. At $n$ times with circular gaps at least $\gamma/(2n)$ the probability of at least $p=\lceil n/2\rceil$ violations is at most
\[
 C\big((Ch/a)^{2p}+e^{Cn-ca}\big).
\]
The probability that the edge is violated for at least half the circle is at most $Ce^{-ca}$.
\end{lemma}

\begin{proof}
Fix $p$ of the marks. Simultaneous violations require disconnection of the two endpoints at each mark. This is a decreasing event. By association its probability can only increase when we condition on absence of all bridges except those on the chosen edge, leaving an isolated pair of circles.

Take disjoint windows of radius $\tau=\gamma/(8n)$ about the chosen marks. In each of the $2p$ half-windows, proceed outwards from its mark. If the first event is a bridge it connects the endpoints at that mark. Thus the first event must be a cut or the half-window must be empty. The unweighted probability for one half-window is at most $h/a+e^{-2a\tau}$. To allow for the cluster weight, bound it by $4\cdot 2^{\#\{\text{cuts}\}}$ and the normalizing factor below by one. This doubles the cut rates and costs a factor $4e^{2\beta h}$. Independence in the tilted Poisson law gives the bound
\[
 4e^{2\beta H}\left(2h/a+e^{-2a\tau}\right)^{2p}.
\]
Sum over at most $2^n$ choices. The bound follows by $2p\ge n$ and $(u+v)^{2p}\le 2^{2p}(u^{2p}+v^{2p})$. For the first assertion use a single mark and a window of radius $\beta/8$.

For the last assertion let $V_-$ be the violation time and $Z(a)$ the chain partition function with this edge at strength $a$. Since the time integral of its spin product is $\beta-2V_-$,
\[
 \E e^{a V_-}=e^{a\beta/2}\frac{Z(a/2)}{Z(a)},\qquad
 \Prb(V_-\ge\beta/2)\le\frac{Z(a/2)}{Z(a)}.
\]
By circular stationarity the logarithmic derivative of $Z$ is $\beta$ times the equal-time edge correlation. The one-mark estimate bounds it below by $\beta/2$ throughout $[a/2,a]$ for large enough $a$. Integrating gives the claim.
\end{proof}

\subsection{From an accurate sign product to the thermal response}\label{sub:predict}

Fix a shortest path $P$ between $x$ and $y$. For $M=K\sqrt\Psi$ with $K$ large, require
\begin{itemize}
\item $M\le a_e\le M+1$ on $P$,
\item $a_e\le (1+r)^{-1}$ on all other edges incident to vertices of $P$.
\end{itemize}
There are $O_D(r)$ restrictions. On the range in \eqref{lower}, $r\le c_0t$ and $\log(1+r)\le C\Psi$. Integrating the half-normal density over each interval shows that the event costs at most $Cr\Psi$ in negative log probability.

Fix such magnitudes. In any observation graph, deleting the restricted edges outside $P$ changes probabilities of trajectory events by a factor at most $e^{2\beta D}$, since the sum of their magnitudes is at most $D$. The remaining path pieces are disjoint chains and a spin flip transformation makes all their signs positive. We now predict a path sign from the observation in the original graph.

With finitely many marks use only $n=\min(m,\lceil L\rceil)$ for prediction. Number the marks in circular order starting at zero and take indices $\lfloor im/n\rfloor$ for $0\le i<n$. Even across the last gap, index spacings are at least $\lfloor m/n\rfloor\ge m/(2n)$, so time gaps are at least $\gamma/(2n)$. Take the majority of the $n$ observed edge spin products, breaking ties arbitrarily. Only the predictor discards data. The sign update still uses every mark.

Set $p=\lceil n/2\rceil$. In Lemma~\ref{strong}, $e^{Cn-ca}=O(1/t)$ for $a\ge K\sqrt\Psi$ since $n\le L+1$ and $K$ is large. If $n=m$, then $p=k$ and $th^{2k}\le\Psi^{k+1}$, so $(Ch/a)^{2p}\le\Psi/t$ for $K\ge C$. If $n<m$, then $2p\ge L$ and $Ch/a\le e^{-1}$ at large $t$, giving a bound of $1/t$. For complete observation take the majority by occupation time, with error $O(1/t)$ on the chain by the last part of the lemma. Restoring the deleted edges, the prediction error in all cases is bounded by $\eta=C\Psi/t$, uniformly over sign configurations.

At update $B$, multiply the known signs on $P\setminus B$ by the predictions on $P\cap B$. By the union bound the squared prediction risk of $W_P$ is at most $4|P\cap B|\eta$. Equation~\eqref{risk} gives
\[
 \ip{W_P}{\LL W_P}\le 4br\eta=:q.
\]
This low energy alone would say little about the observable $f$. For its alignment with $W_P$ we need the error at a \emph{single} time in the full graph. Applying the first estimate of Lemma~\ref{strong} with the same deletion gives
\[
 W_P(\eps)f(\eps)\ge1-Cr(t^{-1}+h^2/\Psi)\ge 3/4,
\]
where the last inequality uses the distance restriction in \eqref{lower} with $c_0$ small. Indeed the measured endpoint product agrees with $W_P$ if all the path bonds are satisfied.

Let $\Pi$ be the spectral projection of $\LL$ on $[0,16q]$. The energy estimate gives $\|(I-\Pi)W_P\|_2\le1/4$. It follows that
\[
 3/4\le\ip{f}{W_P}\le\|\Pi f\|_2+1/4,\qquad
 \ip{f}{e^{-t\LL}f}\ge\tfrac14 e^{-16tq}.
\]
Restrict the magnitude average to the chosen event. Its cost and $tq\le Cr\Psi$ prove \eqref{lower} and complete the proof of Theorem~\ref{main}.

\subsection{Many observations in a short interval}

The number of observations can be misleading when their times coalesce. Write $\Psi_q$ for the scale in Theorem~\ref{main} with $q$ in place of $m$.

\begin{proposition}\label{clusters}
Suppose a finite schedule is covered by $q$ arcs of length at most $B_0/\sqrt{\Psi_q}$, with $B_0$ fixed. Then \eqref{upper} holds with $\Psi_q$ in place of $\Psi$. If $q$ of the marks, including zero, have circular gaps at least $\gamma/q$, then \eqref{lower} holds with the same substitution, including in its distance restriction. Constants may also depend on $B_0$.
\end{proposition}

For example, fix $r$ and $h>0$. Take any number of distinct marks in an interval of length at most $t^{-1/4}$ containing zero. As $\sqrt{\Psi_1}\asymp t^{1/4}$, taking $q=1$ gives $-\log F(t)\asymp\sqrt t$ regardless of their number.

\begin{proof}
Use $M=\alpha\sqrt{\Psi_q}$ in the upper bound. For $\Psi_q\le2L^2$ the full path overlap suffices. Otherwise $q\le M$ for large $t$ as in Section~\ref{sub:upper}. Choose $\alpha$ small enough that $B_0\alpha\le\beta/8$. Each covering arc has length at most $\tau=\beta/(8M)$. Discard arcs containing no marks, enlarge each remaining arc by $\tau$ at both ends, and merge touching or overlapping arcs. Total length is at most $3q\tau<\beta$.

A piece formed from $j$ enlarged arcs has length $s\le3j\tau$ and a margin of length $\tau$ at each end free of marks. Require no flips across its entire middle of length $s-2\tau$ in the comparison at $v$ in Lemma~\ref{overlap}. The two margin matrices are unchanged, and the ratios in that proof are still at least $c/j$. Thus a piece costs a factor $e^{-Cj}$ for a preferred constant report and $e^{-Cj}(h/M)^2$ for its opposite. The group sizes $j$ sum to at most $q$. Balancing choices across the pieces gives overlap at least $(c h/M)^{2\lceil q/2\rceil}$ for $h>0$ with $c$ independent of $\alpha$. Decreasing $\alpha$ if needed finishes the upper bound as before.

For the lower bound, apply the prediction argument of Section~\ref{sub:predict} to the $q$ separated marks, taking a further subset there if needed. Its squared error bounds the loss under the posterior using all observations by \eqref{risk}. The estimates for the magnitude event and the projection use $\Psi_q$ throughout.
\end{proof}

\section{Which bonds affect the initial loss?}\label{secbranches}

We return to a single observation time. Now fix the graph and vary the common transverse field. Add an auxiliary labelled edge $a_*$ from $x$ to $y$, allowing a parallel pair. For a physical edge $e$, let $S_e$ consist of the articulation vertices separating the interiors of $a_*$ and $e$. Equivalently these are the articulation vertices on the route between the two edge blocks in the block-cut tree of the augmented graph. Use bridges as one-edge blocks and allow a pair of parallel edges to be a cycle. Put $k_e=|S_e|$. Write $\mathcal D$ for the bridges of the original graph whose deletion leaves $x$ connected to $y$.

For this section write $f_h(J)$ for the full thermal response. Let $J^{(e)}$ replace the entire coupling on $e$ by an independent standard normal, and let $J^{[e]}$ replace only its sign by a fresh fair sign. Define
\[
 L_e=\tfrac12\E(f_h(J)-f_h(J^{(e)}))^2,\qquad
 L_e^s=\tfrac12\E(f_h(J)-f_h(J^{[e]}))^2 .
\]

\begin{theorem}\label{branches}
For $0\le h\le H$, with constants allowed to depend on the fixed graph,
\[
 L_e\asymp h^{4k_e},\qquad
 L_e^s\asymp h^{4k_e}\ \ (e\notin\mathcal D),\qquad
 L_e^s=0\ \ (e\in\mathcal D).
\]
Here $h^0=1$ also at zero. For either observation rule with one slice, the contribution of block $B$ to $-F'(0)$ satisfies
\begin{equation}\label{derivative}
 \E_a\mathcal D_B(f)\asymp\sum_{e\in B\setminus\mathcal D} h^{4k_e},
\end{equation}
where an empty sum gives exact zero.
\end{theorem}

The marked block consists of the extra edge and the union of simple $x$--$y$ paths. Thus only that union matters classically. Shielding across a single vertex with zero transverse field was proved in reduced-state form by M\'oller, de Paula and Drumond \cite[Theorem 2$'$ in the preprint]{Moller}. Here we need both the vanishing and a matching lower bound after the field is turned on. An edge at the end of a chain of $k$ dangling edges has full-refresh loss of order $h^{4k}$, while its sign alone has no effect. In a cycle attached at a single vertex of the marked block, the sign of a cycle edge already has loss of order $h^4$.

\subsection{Vanishing and regularity}

Allow separate fields $h_v$. When $v\in S_e$ and $h_v=0$, the $Z_v$ spin is fixed in each of two trace sectors. The two sides factor conditional on its value. The side containing $e$ has no other marked vertex. Its partition function is independent of the value at $v$, by simultaneous spin flip on that side. This factor cancels in the response, which is then independent of $J_e$. For a bridge in $\mathcal D$ a spin flip of the entire unmarked component removes its sign at all fields.

Conjugating by $Z_v$ gives evenness in $h_v$. Derivatives of any given order in fields and couplings are bounded uniformly in their real values. Indeed differentiation inserts norm-one matrices into the ordered exponential. For segments $e^{t_i\beta A_{\mathcal G}}$ with $\sum_i t_i=1$, trace H\"older with exponents $1/t_i$ bounds the absolute trace of the integrand by $Z_{\mathcal G}$. Summing over insertion orders and integrating over simplices gives the bound $\beta^n Z_{\mathcal G}$ for the derivative of order $n$ of either numerator or denominator. The ratio follows by induction.

For two coupling vectors differing only at $e$, apply the integral Taylor formula to their response difference in each separator field, through its second derivative. The constant and linear terms vanish on every corresponding coordinate plane. We obtain
\begin{equation}\label{factor}
 |f(J)-f(J')|\le C\prod_{v\in S_e} h_v^2 .
\end{equation}
The same bound holds for a derivative of this difference in either value of the changed coupling. This proves the upper estimates and permits comparison with a deleted bond.

\subsection{A walk through the separating vertices}

Take positive magnitudes in $[1,2]$. Let $f_+$ be the all-positive response, $f_{\rm del}$ the response with $e$ deleted and $f_-$ the one with its sign reversed. In the positive graphical law of Lemma~\ref{strong}, let $C$ be connection of the two marks at time zero, $D'$ connection without bridges of type $e$, and $T$ consistency after reversal. Then
\begin{align}
 f_+-f_{\rm del}&\ge \Prb_+(C\setminus D'),\label{compare1}\\
 f_+-f_-&\ge 2\Prb_+(C\cap T\cap\{\text{connecting sign is negative after reversal}\}).\label{compare2}
\end{align}
Indeed deletion conditions on the absence of such bridges, a decreasing event, and $D'$ is increasing. Reversal conditions on $T$, also decreasing, and the response is the conditional connection probability less twice the conditional probability of a negative connection. Positive association gives the inequalities.

There is an $x$--$y$ walk through $e$ visiting precisely the vertices of $S_e$ twice, with all other visited vertices used once. It traverses $e$ once unless $e\in\mathcal D$, in which case it traverses it twice. To see this, if $e$ lies in the marked block take a simple path using it. Otherwise take a cycle in the marked block through $a_*$ and the first separator, and delete $a_*$. Insert an excursion at that separator. In each intervening block use the two arcs of a cycle through its entrance and exit for the outgoing and return journeys. In the last block use a cycle through the entrance and $e$. For a bridge block use the bridge twice. These choices use the common-cycle characterization of biconnected blocks, subdividing a prescribed edge if necessary. Distinct blocks along the route meet only at consecutive separators.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.96cm,y=0.85cm,thick,
 dot/.style={circle,fill=black,inner sep=1.7pt},
 travel/.style={-{Stealth[length=2mm]},blue!60!black,very thick}]
 \draw (0,0)--(1.35,0)--(2.7,0) (1.35,0)--(1.35,1.1)--(1.35,2.2);
 \foreach \xx/\yy/\name/\where in {0/0/x/below,1.35/0/v/below,2.7/0/y/below,1.35/1.1/w/left,1.35/2.2/z/above}
  \node[dot,label=\where:$\name$] at (\xx,\yy) {};
 \node[right] at (1.35,1.65) {$e$};
 \begin{scope}[xshift=4.55cm]
 \foreach \yy/\name in {0/v,1.1/w,2.2/z}{
  \draw[gray] (0,\yy)--(6.2,\yy);
  \node[left] at (0,\yy) {$\name$};
 }
 \foreach \xx/\yy in {1.16/0,3.15/0,3.1/1.1,5.35/1.1}{
  \draw[white,line width=4pt] (\xx-0.09,\yy)--(\xx+0.09,\yy);
  \draw (\xx-0.06,\yy-0.11)--(\xx+0.06,\yy+0.11);
 }
 \draw[travel] (1.45,0)--(1.8,0)--(1.8,1.1);
 \draw[travel] (1.8,1.1)--(2.55,1.1)--(2.55,2.2);
 \draw[travel] (2.55,2.2)--(4.1,2.2);
 \draw[travel] (4.1,2.2)--(4.1,1.1)--(4.8,1.1);
 \draw[travel] (4.8,1.1)--(4.8,0)--(5.7,0);
 \node[below] at (1.45,0) {from $x$};
 \node[below] at (5.7,0) {to $y$};
 \node[above] at (3.1,2.2) {imaginary time};
 \end{scope}
\end{tikzpicture}
\caption{The marked pair is $x,y$. A walk visits $v,w$ twice and traverses $e$ in both directions. The right panel unfolds three time circles from left to right. The two cuts on each repeated circle separate its two visits. The four cuts cost order $h^4$ in the response and $h^8$ in the squared loss.}
\label{fig:walk}
\end{figure}

Place one bridge per step at strictly increasing times between $0$ and $\beta$. At a twice-visited vertex the two visit intervals leave two gaps on the circle. Place one cut in each gap, also when that vertex is $x$ or $y$. Require one event in a small fixed window about each prescribed time and no others. Contracting uncut pieces gives a chain between the marks, as in Figure~\ref{fig:walk}. All its bridges are needed. The diagram is consistent after reversal, with negative connecting sign if $e$ was used once.

The independent Poisson probability is bounded below by $c\prod_{v\in S_e}h_v^2$. The positive cluster weight is at least one and its normalizer is bounded above by $2^{|V|}e^{\beta H|V|}$. Thus \eqref{compare1} and, for the eligible edges, \eqref{compare2} have the required lower bounds. For full refresh replace the deleted coupling by an independent draw sufficiently near zero. The differentiated bound in \eqref{factor} permits a fixed neighborhood, uniformly over the fields. Take the original couplings in $[1,2]$. For sign refresh take the original signs all positive and reverse the specified one with all magnitudes in $[1,2]$. These events have positive probability independent of the fields. Squaring proves the single-edge assertions.

\subsection{The cost of a block and an inference consequence}

Differentiation at zero gives $-F'(0)=\sum_B\E_a\mathcal D_B(f)$, since the finite generator has bounded norm uniformly in the magnitudes. For the upper bound in \eqref{derivative}, discard $Y$ in \eqref{risk} and apply the product variance inequality in the signs of $B$. This gives at most $\sum_{e\in B}L_e^s$. For the lower bound reveal all signs other than one $e\in B$ in addition to $Y$. On the compact event of magnitudes in $[1,2]$ each single-slice outcome has likelihood bounded away from zero for either sign, by positivity of the finite Gibbs matrix and compactness. Both posterior probabilities are bounded below. The conditional variance is consequently at least a constant times the squared difference between the two responses on this event. Restrict further to all other signs positive, an event of probability $2^{1-|E|}$ before observing $Y$. The preceding sign comparison then applies to the two possible values at $e$. Taking the largest of these lower bounds proves \eqref{derivative} since the block is fixed.

For a separate interpretation, let $\xi$ be independent fair spins and observe $Y_{ij}=\beta\xi_i\xi_j+g_{ij}$ with independent standard Gaussian noise. Completing the square gives the classical posterior mean $b(Y)=f_{h=0}(Y)$ for $U=\xi_x\xi_y$, the Gaussian synchronization setting of \cite{AB}. For $k_e>0$ this mean ignores $Y_e$. Put $A=f_h(Y)$ and $\bar A=\E[A\mid Y_{-e}]$. Orthogonal projection gives
\[
 \E(A-U)^2-\E(\bar A-U)^2=\E(A-\bar A)^2\asymp h^{4k_e}.
\]
Indeed the last variance is half the squared difference averaged over two independent conditional draws at $e$. The conditional law is a mixture of unit Gaussians of means $\pm\beta$. The two intervals used for the full-refresh lower bound have uniformly positive probabilities in this mixture. The other required intervals have positive joint probability by conditioning on $\xi$. The upper bound is \eqref{factor}. In this experiment averaging out a classically irrelevant observation strictly improves the transverse-field estimate for $h>0$.

\section{Changing routes on a square}\label{routes}

Why work with a whole space of sign characters in the upper bound? An independent refresh outside $K$ acts by $P_K$, keeping $W_S$ if $S\subseteq K$ and killing it otherwise. A sequence of such steps keeps only the intersection of the retained sets. Inserting the observation of a single spin configuration can change this conclusion.

Take an isolated simple cycle $C$ with positive magnitudes, and observe one slice. For a set of vertices $A$ let $s_A=\prod_{v\in A}s_v$ and let $f_{C,A}$ denote its thermal mean on the cycle. Write
\[
 b_T=\E_\eps[W_T f_{C,\partial T}],\qquad T\subseteq C .
\]
The spin marginal is uniform, and gauge covariance gives $\E[W_T\mid s]=b_Ts_{\partial T}$. Only $T$ and $C\setminus T$ have this boundary in the cycle. Expanding $f_{C,\partial T}$ and leaving exterior signs unchanged gives, for $T=S\cap C$,
\[
 R_C W_S=b_T^2 W_S+b_T b_{C\setminus T}W_{S\triangle C}.
\]

We have $b_\varnothing=1$ and $b_C=0$. For a nonempty proper $T$ both coefficients $b_T,b_{C\setminus T}$ are strictly positive. Indeed, their sum is the all-positive response $F_+$ for $\partial T$ and the absolute value of their difference is $|F_-|$ for one reversed sign. To see $F_+>|F_-|$, mark the vertices of $\partial T$ at time zero. The event that each component has an even number of marks is increasing. Its probability under the positive law is $F_+$, by averaging the independent component spins. Conditioning on consistency after reversal can only decrease that probability, as in \eqref{compare2}. In the conditional average for $F_-$ the even event contributes both signs with positive probability. Take no cuts and exactly one bridge on each edge of $T$ and none elsewhere, or do the same on $C\setminus T$. Both diagrams are forests after contraction and their marked products have opposite signs.

Now let the entire graph be a square and let $P,Q$ be the two arms between opposite corners. Then $f=b_P W_P+b_Q W_Q$. Consequently
\[
 \ip{f}{P_P R_C P_Q R_C P_P f}=b_P^4 b_Q^2>0,
 \qquad
 \ip{f}{P_P P_Q P_P f}=0.
\]
In the first experiment the component along $W_P$ can pass to $W_Q$ before the signs on $P$ are erased, then return to $W_P$. No edge survives all three independent refreshes.

\paragraph{Scope.}
At every fixed finite vector of magnitudes the bounds in Section~\ref{loss} give exponential decay in clock time on the marked space. The slower laws of Theorem~\ref{main} arise after averaging over the frozen magnitudes. They describe the information retained by the specified posterior updates. Establishing equilibrium spin-glass order or slow relaxation under a physical spin dynamics would require a further argument.

\newcommand{\paperdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\preprint}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}

\end{document}